\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\numberwithin{equation}{section}
\usepackage[a4paper,margin=27mm,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{24,64,100}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfauthor={Guoqing Wang and Wenkai Yang},
 pdftitle={A proof of the Alon--Jaeger--Tarsi conjecture on nowhere-zero vectors over F5}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem*{conjecture}{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F_5}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\ann}{\operatorname{ann}}
\newcommand{\dR}{\mathrm d}
\newcommand{\cP}{\mathcal P}
\newcommand{\cC}{\mathcal C}
\newcommand{\om}{\Omega}
\newcommand{\ex}{\varepsilon}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\kk}{\mathbf k}
\newcommand{\w}{\wedge}
\allowdisplaybreaks
\title{\vspace{-3.1em}\textbf{A proof of the Alon--Jaeger--Tarsi conjecture\\ on nowhere-zero vectors over $\F$}}
\author{Guoqing Wang and Wenkai Yang}
\date{}
\begin{document}
\maketitle
\vspace{-2.1em}
\begin{abstract}
Let $\mathbb F_q$ be the finite field of order $q$. A vector in
$\mathbb F_q^n$ is called \emph{nowhere zero} if all its coordinates
are nonzero. In 1981 Jaeger asked whether every nonsingular matrix
over $\F$ maps some nowhere-zero vector to a nowhere-zero vector.
In 1989 Alon and Tarsi conjectured that this holds over $\mathbb F_q$
for every $q\ge4$. Earlier results cover all such fields except $\F$.
In this paper we prove the conjecture in full by settling the case
$q=5$ in every dimension. Furthermore, we give a direct proof of
the affine form of the conjecture. Namely,
for every $q\ge4$, every nonsingular $n\times n$ matrix $A$ over
$\mathbb F_q$ and all $a,b\in\mathbb F_q^n$, there exists
$x\in\mathbb F_q^n$ such that both $x-a$ and $Ax-b$ are nowhere zero.
\end{abstract}

\begin{center}
\small\textit{2020 Mathematics Subject Classification.}
Primary 15B33. Secondary 11B30, 05B35.
\end{center}

\section{Introduction}

Let $\mathbb F_q$ be the finite field of order $q$. A vector in
$\mathbb F_q^n$ is \emph{nowhere zero} if each of its coordinates
is nonzero. Whether a vector has this property depends on the choice
of basis. Given two bases of an $n$-dimensional vector space over
$\mathbb F_q$, is there a vector whose coordinates are all nonzero
in both bases?

One motivation for this question comes from graph colouring
\cite{AT}. A graph whose edges can be partitioned into two forests
is $4$-colourable. Indeed, every nonempty subgraph has a vertex of
degree at most three, so the assertion follows by induction.
If the colours are elements of $\mathbb F_q$, a colouring $c$ is
proper precisely when $c(u)-c(v)\ne0$ for every edge $uv$.
The linear forms $c\mapsto c(u)-c(v)$ associated with the edges of
a forest are linearly independent, as one sees by successively
removing leaves. Extend each family to a basis of the dual space.
Evaluating the forms in either basis gives the coordinates of $c$
in the corresponding primal basis.

If $x$ is the coordinate vector in the first basis, then its
coordinate vector in the second is $Ax$ for a nonsingular matrix
$A$. Jaeger posed the problem for $q=5$ in 1981 at the Sixth
Hungarian Combinatorial Colloquium in Eger \cite{Jaeger}.
Alon and Tarsi subsequently proposed the general form of the problem.

\begin{conjecture}[\textbf{Alon--Jaeger--Tarsi, 1989, \cite{AT}}]
Let $q\ge4$ be a prime power and let $n\ge1$. For every nonsingular
$n\times n$ matrix $A$ over $\mathbb F_q$, there exists a vector
$x\in\mathbb F_q^n$ such that both $x$ and $Ax$ are nowhere zero.
\end{conjecture}

The lower bound on $q$ is best possible. Over $\mathbb F_3$, any
two nonzero elements are equal or opposite. Thus the nonsingular
matrix $\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$
maps every nowhere-zero vector to one with a zero coordinate.

The affine form of the problem allows one prescribed forbidden value
in each input and output coordinate. It is a special case of matrix
choosability as studied by DeVos \cite{DeVos}. Alon and Tarsi
\cite[Proposition~1]{AT} proved a result implying this form for
all proper prime powers $q=p^k$, $k\ge2$. Nagy and Pach \cite{NP}
proved the affine form for primes $p>61$, $p\ne79$, using group
ring identities. Peng and Wu \cite{PW} proved the original conjecture
for $p\ge37$.
Abdul-Hadi \cite{AH7}, Jafari \cite[version~1]{Jafari} and Wu and Peng \cite{WP} proved the affine result for all primes $p\ge7$.

These results leave only the field $\F$. Over this field, Yu's
permanent rank bound \cite{Yu} gives the conjecture for $n\le7$.
Zeng, Liu and Ratnavelu \cite{ZLR} treated $n=8$, and Luo et al.\
\cite[Appendix~F.3]{TCS} reported a formally verified proof for
$n\le9$. The SII MathRSI Team \cite{SII} extended the range to
$n\le13$. Abdul-Hadi obtained the affine result in arbitrary dimension
under restrictions on the matroid of the input and output forms
\cite{AHcyc}.
For general matrices he proved the affine result through dimension~27 \cite[Theorem~1.1]{AH27}.
These results leave the unrestricted case over $\F$ for $n\ge28$.

In this paper we settle the remaining case and thereby complete
the proof of the Alon--Jaeger--Tarsi conjecture. In fact, we prove
the following affine form over $\kk=\F$ in every dimension.

\begin{theorem}\label{main}
Let $n\ge1$, $A\in\mathrm{GL}_n(\kk)$ and $a,b\in\kk^n$.
There exists $x\in\kk^n$ such that
$$
                   x_i\ne a_i,\qquad (Ax)_i\ne b_i
                      \quad (1\le i\le n).
$$
\end{theorem}

Taking $a=b=0$ gives the conjecture over $\F$. Conversely, as
observed by the SII MathRSI Team \cite{SII}, the conjecture for all
invertible matrices of a fixed order implies the affine assertion
at that order. Indeed, let $c=Aa-b$ and choose $\lambda\ne0$ so that
$M=A+\lambda c e_1^{\mathsf T}$ is invertible, where $e_1$ is the
first standard basis vector. This is possible since $\det M$ is
affine in $\lambda$ and nonzero at zero. If $z$ and $Mz$ are nowhere
zero, then $x=a+z/(\lambda z_1)$ works, since $Ax-b=Mz/(\lambda z_1)$.
Our proof gives the affine assertion directly. We include a proof
for the other fields in Corollary~\ref{full}.

To prove Theorem~\ref{main}, we consider the columns of
$[-A\mid I_n]$, which form two bases of $\F^n$. Writing
$u=x-a$ and $v=Ax-b$, we seek a solution of
$$
                      v-Au=Aa-b
$$
in which all $2n$ coordinates of $(u,v)$ are nonzero. Thus the
problem is to represent an arbitrary vector as a linear combination
of the columns with every coefficient nonzero. This formulation
appears for proper prime powers in Szegedy \cite[Lemma~25]{Sz}
and for primes at least seven in Abdul-Hadi \cite{AH7}.

Equivalently, the subset sums of three copies of each of the two
bases must cover $\F^n$. Indeed, adding the sum of all $2n$ columns
translates the allowed coefficients $\{0,1,2,3\}$ to $\F^\times$.
The additive basis conjecture of Jaeger, Linial, Payan and Tarsi
\cite{JLPT}, proved by Keevash \cite{K} and Zhou \cite{Zhou}, gives
coverage for any eight bases over $\F$. Here we have six bases
with a prescribed repetition pattern.

We work with lists of vectors, treating different occurrences as
different labels. For a list $E$ on a space $V$, define
$$
 d_V(E)=\max_{J\le V}\big(2\codim_V J-|E\setminus J|\big).
$$
Here $E\setminus J$ is the list of labels whose vectors do not belong to $J$.
For two concatenated bases this invariant is zero. We show that
whenever $d_V(E)=0$ and $\dim V=n$, there is a product of $4n$
linear forms from $E$, using each label at most three times, in
which the coefficient of $X_1^4\cdots X_n^4$ is nonzero.
The use of such a coefficient to obtain subset sums goes back to
Alon, Linial and Meshulam \cite[Corollary~3.4]{ALM}.

The Koszul complex used by Keevash \cite{K} and the independent-face
complex of Wu and Peng \cite{WP} motivate our approach.
In Section~\ref{sec:spaces} we introduce a complex of polynomial
differential forms. In Section~\ref{sec:proof} we prove a bound on
its cohomology and use it to deduce the coefficient assertion and
Theorem~\ref{main}. The key step is to show that a counterexample of
least rank to the cohomology bound would have a hyperplane missing
exactly three labels. Interpolation at three field elements then
allows us to construct a closed lift across a suitably chosen
hyperplane, yielding a contradiction.

\section{Notation and preliminaries}\label{sec:spaces}

All vector spaces are finite dimensional over $\kk$.
We identify the vectors of $V$ with the linear polynomials in $\Sym V$.
In a list $M$ of nonzero vectors, repeated vectors have distinct labels.
Let $M+v$ denote the list obtained by adjoining a label $v$ to $M$, and let
$$
 \cP_d(M)=\spn\left\{\prod_{u\in I}u:
             I\subseteq M,\ |I|=d,\ \langle M\setminus I\rangle=V\right\}.
$$
This is the degree-$d$ central polynomial space of zonotopal algebra \cite{HR}.
If $\langle M\rangle\ne V$ or $d<0$, then $\cP_d(M)=0$.
For $V=0$ we have $\cP_0(\varnothing)=\kk$.

For a subspace $J\le V$, let $\nu_J f$ denote the largest $h$ such that $f$ belongs to the $h$th power of the ideal generated by $J$, with $\nu_J0=\infty$.
In a basis extending a basis of $J$, this is the minimum total degree in the variables from $J$ among the nonzero monomials of $f$.
For $f=\sum_u a_u u$ summed over monomials $u$, let $[u]f=a_u$.
If $V=K\oplus\langle T\rangle$ and $f=\sum_h T^hf_h$ with $f_h\in\Sym K$, let $[T^h]f=f_h$.
For $f$ homogeneous of degree $d$, its \emph{transverse degree} at $K$ is $\deg_T f=d-\nu_K f$.

\begin{lemma}\label{central}
A homogeneous polynomial $f$ of degree $d$ belongs to $\cP_d(M)$ if and only if its transverse degree at each hyperplane $K$ is at most $|M\setminus K|-1$.
In that case
$$
              \nu_J f\ge d-|M\setminus J|+\codim_V J
                        \qquad(J\le V).
$$
\end{lemma}
\begin{proof}
For each generating product $\prod_{u\in I}u$, the list $M\setminus I$ spans $V$, so $|(M\setminus I)\setminus J|\ge\codim_V J$.
Thus $|I\cap J|\ge d-|M\setminus J|+\codim_V J$, which proves the inequality and the necessity of the hyperplane bounds.
We prove sufficiency by induction on $|M|$.
The assertion is clear for $V=0$, and if $\langle M\rangle\ne V$, a hyperplane containing $M$ forces $f=0$.
Otherwise let $v\in M$ and reduce $f$ modulo $v$.
The bounds for the projected list in $V/\langle v\rangle$ follow from those at the preimages of its hyperplanes, with zero vectors removed from the list.
By induction the reduction is a linear combination of generating products.
Lifting with the original labels yields $g\in\cP_d(M)$, since the complementary labels include $v$ and span $V$ modulo $v$.
If $f=g$, we are done.
Otherwise $v\mid f-g$, and division by $v$ lowers the transverse degree by one at $K$ if $v\notin K$ and preserves it if $v\in K$.
Thus $(f-g)/v\in\cP_{d-1}(M\setminus\{v\})$ by induction.
Hence $f\in\cP_d(M)$.
\end{proof}

The variables $x$ and differentials $\dR x$ have weight one.
On forms we apply $[T^h]$ componentwise, and $\nu_J$ and $\deg_T$ denote the minimum order and maximum degree of the polynomial components.
Let $D$ be the polynomial exterior derivative and let
$$
        \cC^j(M,w)=\cP_{w-j}(M)\otimes\bigwedge^j V .
$$
Differentiating a generating product removes one factor at a time, so the complementary list still spans $V$.
Thus $\cC(M,w)$ is a subcomplex of the polynomial de Rham complex $\om(V)_w$.
For $v\ne0$, the relative complex $\cC_v(M,w)$ has $\bigwedge^j(V/\langle v\rangle)$ in place of $\bigwedge^j V$.
Reducing the exterior factors of $D$ modulo $\dR v$ defines $D_v$.
The exterior projection is surjective in every degree and preserves the polynomial variables.

\begin{lemma}\label{release}
Let $v\in V\setminus\{0\}$.
The quotient $\cC(M+v,w)/\cC(M,w)$ is a direct sum over the hyperplanes $K$ with $v\notin K$.
For each such $K$, let $m=|M\setminus K|$.
With a transverse variable at $K$, the summand in degree $j$ is
$$
          \bigoplus_{e=0}^1
          \cC^{j-e}(M\cap K,w-m-e)\otimes
               \Sym^m(V/K)\otimes\bigwedge^e(V/K).
$$
The differential is that on $K$, with the sign determined by the order of the exterior factors.
For $\cC_v(M+v,w)/\cC_v(M,w)$ only $e=0$ occurs, with the ordinary complex $\cC$ on $K$.
\end{lemma}
\begin{proof}
For each $K$ with $v\notin K$, let $V=K\oplus\langle T\rangle$ with any $T\notin K$.
We split the exterior factors accordingly and apply $[T^m]$ to each form.
For $f\in\cP_d(M+v)$ and $G<K$, Lemma~\ref{central} yields
$$
 \nu_G f\ge d-(m+1)-|(M\cap K)\setminus G|+\codim_V G
   =(d-m)-|(M\cap K)\setminus G|+\codim_K G .
$$
Since $\nu_G([T^m]f)\ge\nu_G f$, the bounds for hyperplanes $G$ of $K$ imply $[T^m]f\in\cP_{d-m}(M\cap K)$.
By Lemma~\ref{central} the common kernel of these maps is $\cC(M,w)$.
Since $\deg_T f\le m$, we have $[(T')^m]f=a^{-m}[T^m]f$ for $T'=aT+x$ with $a\in\kk^\times$ and $x\in K$.
Thus the summand at $K$ is independent of $T$, although the splitting into the parts $e=0,1$ may depend on $T$.
Differentiation in $T$ does not contribute to $[T^m]$.
In the relative complex we may let $T=v$, since $K$ maps isomorphically onto $V/\langle v\rangle$.

We lift each summand separately.
For $h\in\cP_{d-m}(M\cap K)$, let $b=\prod_{u\in M\setminus K}u$.
Then $[T^m]b\ne0$ and $[T^m](hb)=h[T^m]b$.
For any hyperplane $J\ne K$, the transverse degree of $h$ at $J$ is at most $|(M\cap K)\setminus J|-1$ by Lemma~\ref{central} at $J\cap K$.
The transverse degree of $b$ at $J$ is $|(M\setminus K)\setminus J|$.
Thus $hb/([T^m]b)$ has transverse degree at most $|M\setminus J|-1$ at every $J\ne K$ and maps to $h$ at $K$.
Together with the exterior splitting this proves surjectivity onto the direct sum.
\end{proof}

After more than $w$ additions of $v$, the bounds in weight $w$ hold automatically at every hyperplane missing $v$.
We call this \emph{saturation along $v$}.
Let $\bar M$ denote the projection of $M$ to $\bar V=V/\langle v\rangle$ with zero vectors removed.
Under a splitting of $V$ the saturated complex is
$$
 \bigoplus_{u=0}^w\om(\langle v\rangle)_u\otimes\cC(\bar M,w-u).
$$
Indeed, the bounds at hyperplanes containing $v$ hold separately for each $[v^h]f$.
In the relative complex the first factor is $\kk v^u$ in exterior degree zero.
For $u>0$ the differential on the line is $D(v^u)=uv^{u-1}\dR v$.
Thus $H^e(\om(\langle v\rangle)_u)\ne0$ implies $u\ge5e$.
The tensor product formula for cohomology over a field follows by splitting each complex into its cohomology and two-term complexes in which the differential is an isomorphism.

For a list $E$ on $V$, let $3E$ denote the list in which each label of $E$ is repeated three times, and let
$$
 C(E,w)=\cC(3E,w),\qquad C_v(E,w)=\cC_v(3E,w).
$$
Thus $v$ is adjoined three times in $C(E+v,w)$ and once in $\cC(3E+v,w)$.
A form is central on $E$ if its polynomial components of degree $d$ belong to $\cP_d(3E)$ for every $d$.
We call $d_V(E)$ the \emph{deficiency} of $E$.
For $J\le V$ let $g_E(J)=|E\cap J|-2\dim J$.
Then $d_V(E)=2\dim V-|E|+\max_{J\le V}g_E(J)$.
Since $g_E(J_1)+g_E(J_2)\le g_E(J_1\cap J_2)+g_E(J_1+J_2)$ by the dimension formula and the label counts, the subspaces maximizing $g_E$ are closed under sums and intersections.
For a hyperplane $K$ and $Q=|E\setminus K|$ we have
\begin{equation}\label{defbound}
 d_K(E\cap K)\le d_V(E)+Q-2,\qquad
 d_{\bar V}(\bar E)\le d_V(E).
\end{equation}
For $J\le K$, we have $\codim_K J=\codim_V J-1$ and $|(E\cap K)\setminus J|=|E\setminus J|-Q$, proving the first inequality.
For $d_{\bar V}(\bar E)$ the maximum in $d_V(E)$ is restricted to subspaces containing $v$.

For subset sums we recall the criterion of Alon, Linial and Meshulam \cite[Corollary~3.4]{ALM}.
Let $B$ have $4n$ columns in $\F^n$ and let $B'$ be the square matrix in which each row of $B$ is repeated four times.
If $\operatorname{per} B'\ne0$, then the subset sums of the columns of $B$ cover $\F^n$.

For the count in Section~\ref{sec:consequences} we recall the equal side length case of Beelen and Datta \cite[Theorem~4.6]{BD}.
Let $S_1,\ldots,S_n$ be sets of size $s\ge2$ in a field, and let $f_1,\ldots,f_l$ be linearly independent polynomials over this field of total degree at most $d\le n(s-1)$ and degree less than $s$ in each variable.
If $(u_1,\ldots,u_n)$ is the $l$th tuple in descending lexicographic order in $\{0,\ldots,s-1\}^n$ among those of sum at most $d$, then
\begin{equation}\label{grid}
 \left|\left\{x\in\prod_{i=1}^n S_i:f_1(x)=\cdots=f_l(x)=0\right\}\right|
 \le\sum_{i=1}^n u_i s^{n-i}.
\end{equation}

\section{Proof of the main theorem}\label{sec:proof}

For $d_V(E)=0$ the following cohomology bound will imply Corollary~\ref{top}.

\begin{theorem}\label{estimate}
For every list $E$ on $V$ and all $j,w$,
$$
          H^j(C(E,w))\ne0\quad\Longrightarrow\quad
                         2j-2w/5\le d_V(E).
$$
\end{theorem}

\noindent\textit{Proof of Theorem~\ref{estimate}.}
We call $2j-2w/5-d_V(E)$ the \emph{excess}.
Assume to the contrary that Theorem~\ref{estimate} fails, and let $E,j,w$ be a counterexample of minimum rank $r=\dim V$ among all lists, degrees and weights.
Then $\langle E\rangle=V$, $r>0$ and $\ex=2j-2w/5-d_V(E)>0$.

We first show that $5\mid w$.
Let $\iota$ be the Euler contraction, the graded derivation with $\iota(\dR x)=x$ and $\iota(x)=0$.
By the product rule $D\iota+\iota D=w\,\mathrm{id}$ in weight $w$.
Suppose that $5\nmid w$ and let $\alpha$ represent a nonzero class in $H^j(C(E,w))$.
Then $\beta=\iota\alpha/w$ satisfies $D\beta=\alpha$ in $\om(V)_w$.
For a hyperplane $K$, let $V=K\oplus\langle T\rangle$ and $Q=|E\setminus K|$.
Let $\alpha=\alpha_0+\dR T\w\alpha_1$ with all exterior factors of $\alpha_0,\alpha_1$ in $K$.
By Lemma~\ref{central}, $\deg_T\alpha\le3Q-1$, so $\deg_T\beta\le3Q$ and $[T^{3Q}]\beta=w^{-1}[T^{3Q-1}]\alpha_1$.
For $G<K$, Lemma~\ref{central} and $\codim_V G=\codim_K G+1$ yield
$$
 \nu_G([T^{3Q-1}]\alpha_1)\ge(w-j+1-3Q)-3|(E\cap K)\setminus G|+\codim_K G .
$$
Thus $[T^{3Q}]\beta\in C^{j-1}(E\cap K,w-3Q)$.
This form is closed since $D\beta=\alpha$ has transverse degree less than $3Q$.

We now show that $\alpha$ has a primitive in $C^{j-1}(E,w)$.
If $[T^{3Q}]\beta$ is exact on $K$, we lift a primitive by multiplying it by $\prod_{u\in 3E\setminus K}u$ and normalizing as in Lemma~\ref{release}.
At every other hyperplane $J$ the lift has transverse degree at most $3|E\setminus J|-1$, and differentiation cannot increase this degree.
Thus subtracting its differential cancels $[T^{3Q}]\beta$ without changing the corresponding components at the other hyperplanes.
By \eqref{defbound} the excess on $K$ is at least
$$
             2(j-1)-2(w-3Q)/5-d_V(E)-Q+2
                     =\ex+Q/5>0.
$$
By minimality, $[T^{3Q}]\beta$ is exact for every $K$.
After these subtractions $\alpha$ has a primitive in $C^{j-1}(E,w)$, a contradiction.
Hence $5\mid w$ and $\ex\ge1$.

We next show that every hyperplane misses at least three labels of $E$.
A coloop is a label whose deletion lowers the rank.
For a coloop $x$, the list splits as a direct sum with the label $x$ on its line.
The complementary labels must span each summand, so the complex factors as a tensor product with weights added.
On the line the polynomial space has basis $1,x,x^2$, so the cohomology has basis $1,x^2\dR x$.
Thus the line contributes at most $4/5$ to $2j-2w/5$.
Deficiency is additive, since replacing a subspace by the direct sum of its intersections with the summands preserves the label count and cannot decrease the codimension.
The line contributes one to the deficiency.
Hence by minimality any spanning list of rank at most $r$ with a coloop has excess at most $-1/5$ whenever its cohomology is nonzero.
In particular $E$ has no coloop, so $Q\ge2$ at every hyperplane.

We claim that $E\setminus\{v\}$ has no coloop for any label $v$ of $E$.
Starting with $3(E\setminus\{v\})$, we adjoin $v$ three times.
For $v\notin K$, after $t\in\{0,1,2\}$ additions we have $m=3(Q-1)+t$ in Lemma~\ref{release}, with $Q=|E\setminus K|$.
In degree $j$ and for $e=1$, the excess on $K$ is at least
$$
       2(j-1)-2(w-m-1)/5-d_V(E)-Q+2
                         =\ex+(Q-4+2t)/5>0.
$$
For $e=0$ the excess increases by $8/5$.
By minimality the quotient has zero cohomology in degree $j$, so each inclusion induces a surjection in this degree by the long exact sequence.
Hence $H^j(C(E\setminus\{v\},w))\ne0$.
Since $d_V(E\setminus\{v\})\le d_V(E)+1$, the excess is nonnegative.
Since $E$ has no coloop, $E\setminus\{v\}$ spans $V$, and its nonnegative excess rules out a coloop.
If some hyperplane missed exactly two labels, deleting one would make the other a coloop.
Thus $Q\ge3$ at every hyperplane.

For each $0\ne v\in V$ we show that some hyperplane $K$ with $v\notin K$ has $Q=3$.
We saturate $3E$ along $v$.
The saturated complex has zero cohomology in degree $j$ by minimality, since $d_{\bar V}(\bar E)\le d_V(E)$ and the line contributes at most zero to $2j-2w/5$.
Since $H^j(C(E,w))\ne0$ and saturation requires only finitely many additions, some inclusion has a nonzero kernel on $H^j$.
By the long exact sequence the connecting homomorphism from degree $j-1$ of the quotient to degree $j$ of the preceding complex is then nonzero.
After $t\ge0$ additions of $v$ we have $m=3Q+t$ in Lemma~\ref{release}.
In degree $j-1$ and for $e=1$, the excess on $K$ is at least
$$
       2(j-2)-2(w-m-1)/5-d_V(E)-Q+2
                          =\ex+(Q+2t-8)/5.
$$
For $e=0$ the excess increases by $8/5$.
Since $\ex\ge1$ and $Q\ge3$, minimality permits nonzero cohomology only when
$$
                  \ex=1,\quad Q=3,\quad t=0,\quad e=1 ,
$$
with equality in the first inequality of \eqref{defbound}.
We call $K$ \emph{critical} if, for the first addition of some $v\notin K$, the connecting homomorphism is nonzero on the summand at $K$ in Lemma~\ref{release}.
For every $v\ne0$ some critical hyperplane misses $v$, so their intersection is zero.
For each critical hyperplane $H$, let
\begin{equation}\label{inside}
             L=E\cap H,\qquad i=j-2,\qquad W=w-10 .
\end{equation}
Then $H^i(C(L,W))\ne0$ and $2i-2W/5=d_H(L)$.
In particular $L$ spans $H$ and has no coloop.

We next prove that $|E\cap J|\le2\dim J$ for all $J\le V$.
For a critical hyperplane $H$, equality in the first inequality of \eqref{defbound} means that $\max_{J\le H}g_E(J)=\max_{J\le V}g_E(J)$.
The intersection of all maximizers of $g_E$ is itself a maximizer and lies in every critical hyperplane, so it is zero.
Thus $\max g_E=g_E(0)=0$.
We call a list with $\max g_E=0$ \emph{sparse} and a subspace $J$ with $g_E(J)=0$ \emph{tight}.
Let $T_E$ denote the largest tight subspace of a sparse list $E$.
For such a list, $d_V(E)=2\dim V-|E|$.
If $v\notin T_E$, then $g_E(J)\le-1$ whenever $v\in J$, so $E+v$ is sparse and $d_V(E+v)=d_V(E)-1$.
Every restriction is sparse, and its tight subspaces are tight in $V$.

By the minimality of the rank $r$ of our counterexample, Theorem~\ref{estimate} holds for all lists, degrees and weights in dimension less than $r$.
The list $L$ in \eqref{inside} attains equality in Theorem~\ref{estimate}.
We consider any sparse spanning list $L$ on a space $H$ of rank less than $r$ with $2i-2W/5=d_H(L)$ and $H^i(C(L,W))\ne0$.
Then $5\mid W$ and $L$ has no coloop.
For $P\ne0$, $\dR P\w\eta=0$ if and only if $\eta$ has $\dR P$ as an exterior factor.

\begin{lemma}\label{one}
For every $P\in H\setminus T_L$, each class in $H^i(C(L,W))$ has a representative $\alpha$ with $\dR P\w\alpha=0$.
\end{lemma}
\begin{proof}
We show that $H^i(C_P(L,W))=0$ by saturating $3L$ along $P$.
In Lemma~\ref{release} only $e=0$ occurs for the relative complex.
For each hyperplane $K$ with $P\notin K$, let $Q=|L\setminus K|$.
After $t$ additions of $P$, the excess on $K$ in degree $i-1$ is at least
$$
        2(i-1)-2(W-3Q-t)/5-d_H(L)-Q+2=(Q+2t)/5>0.
$$
Hence each inclusion induces an injection on cohomology in degree $i$ by minimality and the long exact sequence.
Since no tight subspace contains $P$, the projected deficiency is strictly less than $d_H(L)$.
In the saturated complex each factor $\kk P^u$ has exterior degree zero, and $2i-2(W-u)/5\ge d_H(L)$.
Hence the saturated group vanishes by Theorem~\ref{estimate} in smaller rank.
Thus every cycle in $C^i(L,W)$ projects to an exact form.
By surjectivity on cochains, we can lift a primitive and subtract its differential from the cycle.
The resulting representative has zero projection, as required.
\end{proof}

\begin{lemma}\label{gen}
The group $H^i(C(L,W+1))$ is spanned by classes of
$$
                           D(u^3v^3\eta),
$$
where $K<H$ is a hyperplane missing exactly the two labels $u,v$ of $L$, $N=L\cap K$, and $\eta\in C^{i-1}(N,W-5)$ is closed.
It suffices to consider $K$ with $H^{i-1}(C(N,W-5))\ne0$.
For each such $K$, the list $N$ spans $K$ and satisfies $2(i-1)-2(W-5)/5=d_K(N)$.
\end{lemma}
\begin{proof}
Since $5\mid W$, every cycle $\alpha\in C^i(L,W+1)$ has the primitive $\beta=\iota\alpha/(W+1)$ in $\om(H)_{W+1}$.
For a hyperplane $K<H$ with $Q=|L\setminus K|$ and transverse variable $T$, the cycle $[T^{3Q}]\beta$ on $K$ has excess at least $(Q-2)/5$ by \eqref{defbound}.
Since $L$ has no coloop, $Q\ge2$.
Thus for $Q>2$ we can eliminate $[T^{3Q}]\beta$ by subtracting an exact form as in the proof of Theorem~\ref{estimate}.
For $Q=2$ we have $[T^6]\beta\in C^{i-1}(N,W-5)$, and sparsity implies $d_K(N)=d_H(L)$.
At each such $K$ we subtract $u^3v^3\eta$ from $\beta$, where $\eta=([T^6]\beta)/([T^6](u^3v^3))$ is closed.
By Lemma~\ref{release}, $u^3v^3\eta$ satisfies the bounds for $3L$ at every other hyperplane.
Its differential satisfies the bound at $K$ as well, since $D\eta=0$.
After all subtractions the remainder of $\beta$ belongs to $C^{i-1}(L,W+1)$, so $\alpha$ is cohomologous to a sum of forms $D(u^3v^3\eta)$.
Replacing $\eta$ by $\eta+D\sigma$ does not change the class, since $u^3v^3D\sigma-D(u^3v^3\sigma)$ belongs to $C^{i-1}(L,W+1)$ by the same transverse degree bounds.
Thus only $K$ with $H^{i-1}(C(N,W-5))\ne0$ are needed, and then $\langle N\rangle=K$ and $2(i-1)-2(W-5)/5=d_K(N)$.
\end{proof}

Under the hypotheses of Lemmas~\ref{one} and~\ref{gen}, let $Z\le H$ satisfy one of the following conditions.
\begin{enumerate}
\item[(a)] $Z=H$ and $T_L=0$.
\item[(b)] $Z\cap T_L=0$ and $|L\cap Z|=2\dim Z-1$.
\end{enumerate}
For $p,q\in Z$ let $R=\kk[s,t]$ with the usual grading, $\tau=s\,\dR p+t\,\dR q$ and $B=R/(s^4,t^4,(s+t)^4)$, where $Ds=Dt=0$.

\begin{proposition}\label{interp}
For every cycle $\alpha\in C^i(L,W)$ there exist $\theta_m\in R_m\otimes C^i(L,W+m)$ for $0\le m\le4$ such that
$$
      \theta_0=\alpha,\qquad D\theta_m=-\tau\w\theta_{m-1}
                    \quad(1\le m\le4),
$$
and $\tau\w\theta_4=0$ modulo $(s^4,t^4,(s+t)^4)$.
If $\dim Z\ge2$, then for every $P\in Z$ each class in $H^i(C(L,W+1))$ has a representative $\xi$ with $\dR P\w\xi=0$.
\end{proposition}
\begin{proof}
We prove both assertions by induction on $\dim Z$ for all $L,H,i,W$ as above with $\dim H<r$.
For $\dim Z\ge2$, we use the first assertion in dimension $\dim Z-1$ to prove the second for $Z$.
We then use the second assertion for $Z$ to interpolate $\theta_1$.
If $Z=0$, then $\tau=0$ and we may let $\theta_m=0$ for $1\le m\le4$.
If $\dim Z=1$, let $Z=\langle P\rangle$.
Since $P\notin T_L$, Lemma~\ref{one} yields $\alpha=\alpha'+D\beta$ with $\dR P\w\alpha'=0$.
Then $\tau\w\alpha'=0$, and $\theta_1=\tau\w\beta$ and $\theta_2=\theta_3=\theta_4=0$ satisfy the assertion since $\tau\w\tau=0$.

Suppose that $\dim Z\ge2$.
We first consider weight $W+1$ and $0\ne P\in Z$, the case $P=0$ being clear.
By Lemma~\ref{gen} it suffices to consider $D(u^3v^3\eta)$ with $L\setminus K=\{u,v\}$, $N=L\cap K$ and $H^{i-1}(C(N,W-5))\ne0$.
If $P\in K$, then $P\notin T_N$ since $T_N\subseteq T_L$.
By Lemmas~\ref{one} and~\ref{gen} we may replace $\eta$ by a representative of its class with $\dR P\w\eta=0$.
Then $\dR P\w D(u^3v^3\eta)=0$.

Suppose that $P\notin K$.
We verify the induction hypotheses for $N$ and $Z'=Z\cap K$.
In case (a), $u,v\in Z=H$, $Z'=K$ and $T_N=0$.
In case (b), $\dim Z'=\dim Z-1>0$ and $Z'\cap T_L=0$, whence $Z'$ is not tight and $|L\cap Z'|\le 2(\dim Z-1)-1$.
In this case $|(L\cap Z)\setminus K|\ge2$, so $L\setminus K=\{u,v\}$ implies that $u,v\in Z$ and $|N\cap Z'|=2\dim Z'-1$.
Moreover, $Z'\cap T_N=0$ since $T_N\subseteq T_L$.
By Lemma~\ref{gen}, $N$ spans $K$ and $2(i-1)-2(W-5)/5=d_K(N)$.

Since $\dim(H/K)=1$, we may rescale $u,v$ so that $u+K=v+K=P+K$, adjusting $\eta$ by the inverse scalar to preserve $u^3v^3\eta$.
Let $a=u-P$, $b=v-P$ and $h=u-v=a-b$.
Then $a,b,h\in Z'$.
If $h=0$, then $\langle u\rangle$ contains two labels of $L$ and hence is tight by sparsity, contrary to $Z\cap T_L=0$.
Thus $h\ne0$ and $h\notin T_N$.

We construct a primitive modulo $\dR P$ using the induction hypothesis for $a,b\in Z'$.
Since $H=K\oplus\langle P\rangle$, we identify $H/\langle P\rangle$ with $K$, so that $D_Pu=\dR a$ and $D_Pv=\dR b$.
Let $\eta_{cd}=[s^ct^d]\theta_{c+d}$ for $c,d\ge0$ and $c+d\le4$, where the $\theta_m$ are obtained by induction for $N,Z',a,b$ and the cycle $\eta$.
Then $\eta_{cd}\in C^{i-1}(N,W-5+c+d)$, $\eta_{00}=\eta$ and, with negative indices interpreted as zero,
$$
 D\eta_{cd}=-\dR a\w\eta_{c-1,d}-\dR b\w\eta_{c,d-1}
                       \qquad(1\le c+d\le4).
$$
For $c+d=5$ let $O_{cd}=\dR a\w\eta_{c-1,d}+\dR b\w\eta_{c,d-1}$.
In degree five the quotient $R/(s^4,t^4)$ has basis $s^3t^2,s^2t^3$.
The multiples of $(s+t)^4$ in this degree yield just one relation, since $s(s+t)^4\equiv s^3t^2-s^2t^3\equiv-t(s+t)^4$ modulo $(s^4,t^4)$.
Thus $\dim B_5=1$ and $s^3t^2=s^2t^3\ne0$ in $B$.
The induction hypothesis in degree five now implies that
\begin{equation}\label{pairzero}
                             O_{23}+O_{32}=0 .
\end{equation}

For $0\le c\le3$ let $(3)_c=3!/(3-c)!$ in $\kk$ and let
$$
 F=\sum_{\substack{0\le c,d\le3\\ c+d\le4}}
       (3)_c(3)_d\,u^{3-c}v^{3-d}\eta_{cd}.
$$
Each summand has weight $W+1$ and exterior degree $i-1$.
Since $(3)_c=(4-c)(3)_{c-1}$ for $1\le c\le3$, the recursion for $D\eta_{cd}$ cancels the contributions to $D_P F$ from the indices $(c-1,d)$ and $(c,d-1)$ whenever $0\le c,d\le3$ and $1\le c+d\le4$.
Only the derivatives of $u^{3-c}v^{3-d}$ for $(c,d)=(1,3),(2,2),(3,1)$ remain.
Since $(3)_2=(3)_3=1$ in $\kk$, we have
\[
 D_P F=u(\dR a\w\eta_{13}+\dR b\w\eta_{22})+v(\dR a\w\eta_{22}+\dR b\w\eta_{31}).
\]
Hence by \eqref{pairzero},
\begin{equation}\label{pairres}
             D_P F=u O_{23}+v O_{32}=h O_{23}.
\end{equation}

We show that $F-u^3v^3\eta$ and $D_P F$ are central on $L$.
For every hyperplane $J\ne K$ of $H$, a polynomial in $\cP_\ell(3N)$ multiplied by $u^cv^d$ with $0\le c,d\le3$ has transverse degree at most $3|N\setminus(J\cap K)|-1+3|\{u,v\}\setminus J|=3|L\setminus J|-1$ by Lemma~\ref{central}.
At $K$ the transverse degree of $F-u^3v^3\eta$ is at most five.
Since $D\eta=0$, the same bound holds for $D_P(u^3v^3\eta)$, proving both assertions.
By \eqref{pairres}, $D_P F$ is a form over $\Sym K$.

We next show that $D_P F$ is exact in $C(N+h,W+1)$.
For polynomials in $\Sym K$, the bounds of Lemma~\ref{central} for $3L$ are equivalent to those for $3(N+h)$.
Indeed, for a hyperplane $G<K$, a hyperplane $J$ of $H$ with $J\cap K=G$ contains both $u,v$ only if $h\in G$.
For $J=G+\langle u\rangle$ we have $v\in J$ if and only if $h\in G$, so the minimum of $|L\setminus J|$ is $|(N+h)\setminus G|$.
The transverse degree at $J$ equals that at $G$ in $K$, and the bound at $K$ holds since the transverse degree there is at most zero.
On forms over $K$ we have $D_P=D$, whence $D_P^2F=0$ implies that $D_P F$ is closed in $C^i(N+h,W+1)$.
Since $h\notin T_N$, the list $N+h$ is sparse with deficiency $d_K(N)-1$.
The excess is $2i-2(W+1)/5-d_K(N)+1=3/5>0$.
By Theorem~\ref{estimate} in rank $\dim K<r$ there exists $\rho\in C^{i-1}(N+h,W+1)$ with $D\rho=D_P F$.

We regard $F-\rho$ as an ordinary form with exterior factors in $K$.
Since $D_P(F-\rho)=0$, we have $\dR P\w D(F-\rho)=0$.
By the equivalence of the bounds for $3L$ and $3(N+h)$, $\rho$ and hence $F-\rho-u^3v^3\eta$ are central on $L$.
Thus $D(F-\rho)$ represents the class of $D(u^3v^3\eta)$, proving the assertion in weight $W+1$.

We now prove the first assertion by interpolation at $(1,\lambda)$ for $\lambda=1,2,3$.
For $1\le m\le4$ the equation $D\theta_m=-\tau\w\theta_{m-1}$ has a solution once the equations of smaller degree hold.
Indeed, $D\alpha=0$ and $\tau\w\tau=0$ imply that the right side is closed.
In degree $i+1$ and weight $W+m$ the excess is $2-2m/5>0$, so the assertion follows from Theorem~\ref{estimate} in rank $\dim H<r$.

For $\lambda=1,2,3$ let $P_\lambda=p+\lambda q$.
If $P_\lambda\ne0$, then $P_\lambda\notin T_L$, and by Lemma~\ref{one} we have $\alpha=\alpha_\lambda+D\beta_\lambda$ with $\dR P_\lambda\w\alpha_\lambda=0$.
For $P_\lambda=0$ let $\alpha_\lambda=\alpha$ and $\beta_\lambda=0$.
Thus the equations at $(1,\lambda)$ have the solutions
$$
         f_{\lambda,1}=\dR P_\lambda\w\beta_\lambda,\qquad
         f_{\lambda,m}=0\quad(2\le m\le4).
$$

We adjust $f_{1,1}$ so that the three values $f_{\lambda,1}$ come from a linear form in $s,t$.
The difference $\Delta=f_{1,1}-2f_{2,1}+f_{3,1}$ is closed since $P_1-2P_2+P_3=0$.
By the assertion in weight $W+1$ we have $\Delta=\xi+D\zeta$ with $D\xi=0$ and $\dR P_1\w\xi=0$.
If $P_1=0$, we may let $\xi=\Delta$ and $\zeta=0$.
For $\lambda=1$ we replace $f_{1,1}$ by $f_{1,1}-\xi-D\zeta$ and $f_{1,2}$ by $-\dR P_1\w\zeta$.
The equations at $(1,1)$ still hold since $D(-\dR P_1\w\zeta)=\dR P_1\w D\zeta$ and $\dR P_1\w\dR P_1=0$.
The new values satisfy $f_{1,1}-2f_{2,1}+f_{3,1}=0$, so there exists $\theta_1$ homogeneous of degree one with $\theta_1(1,\lambda)=f_{\lambda,1}$ for $\lambda=1,2,3$.
By linearity $D\theta_1=-\tau\w\alpha$.

For $m=2,3,4$ in succession, let $\theta_m$ be a solution of $D\theta_m=-\tau\w\theta_{m-1}$.
Since $\theta_{m-1}(1,\lambda)=f_{\lambda,m-1}$, each difference $f_{\lambda,m}-\theta_m(1,\lambda)$ is closed.
Interpolating these differences by a polynomial of degree at most two in $\lambda$ and homogenizing to degree $m$, we obtain a $D$-closed polynomial in $s,t$.
Adding it to $\theta_m$ ensures that $\theta_m(1,\lambda)=f_{\lambda,m}$.
In particular, $\theta_4(1,\lambda)=0$ for $\lambda=1,2,3$.
For every homogeneous quintic $f$ one has
\begin{equation}\label{quad}
    [s^3t^2]f+[s^2t^3]f
             =-\sum_{\lambda=1,2,3}(\lambda^2+\lambda)f(1,\lambda).
\end{equation}
Indeed, $\lambda^2+\lambda=0$ for $\lambda=0,-1$, and for $1\le k\le7$ the sum $\sum_{\lambda\in\kk}\lambda^k$ is $-1$ if $k=4$ and zero otherwise.
In $B$ we have $f=([s^3t^2]f+[s^2t^3]f)s^3t^2$.
Thus \eqref{quad} with $f=\tau\w\theta_4$ implies the required vanishing and completes the induction.
\end{proof}

Let $H$ be a critical hyperplane of the counterexample of minimum rank to Theorem~\ref{estimate}, with $L,i,W$ as in \eqref{inside}.
Rescaling the three labels of $E\setminus H$ does not change the central polynomial spaces.
Thus we may assume that $E\setminus H$ consists of
$$
                       x,\qquad y=x+p,\qquad z=x+q
$$
with $p,q\in H$.
If $p,q\in T_L$, then $T_L+\langle x\rangle$ contains at least $2\dim T_L+3$ labels, contrary to the sparsity of $E$.
Hence $\{p,q\}\nsubseteq T_L$.

\begin{lemma}\label{lift}
Suppose that each class in $H^i(C(L,W))$ has a representative $\alpha$ satisfying the first assertion of Proposition~\ref{interp} for $p,q$.
Then the connecting map from the summand at $H$ is zero.
\end{lemma}
\begin{proof}
We construct a closed lift of each class in degree $j-1$ of the summand at $H$ in Lemma~\ref{release}.
For the first addition of any $v\notin H$ we have $m=9$, and the summand with $e=0$ has zero cohomology in degree $j-1$ by minimality since $2(i+1)-2(W+1)/5-d_H(L)=8/5>0$.
With $V=H\oplus\langle x\rangle$ and $\bar x=x+H$, each class for $e=1$ has a representative $\bar x^9\,\dR\bar x\w\alpha$ with $\alpha$ as in the hypothesis.
The component of the lift at each other hyperplane must vanish in the quotient.

Let
$$
     A_0=\kk[u,s,t]/(u^4,s^4,t^4),\qquad l=u+s+t,
     \qquad A_0/lA_0=B .
$$
On forms over $H$ with parameters in $A_0$, let $\nabla=D+\tau\wedge$, so that $\nabla^2=0$.
For $a=\sum_{m=0}^4\theta_m(s,t)$ as in Proposition~\ref{interp}, $\nabla a=\tau\w\theta_4$ is homogeneous of degree five in $s,t$ and is zero modulo $l$.
A linear section of multiplication by $l$ from $(A_0)_4$ onto $l(A_0)_4$ yields $b$, initially concentrated in degree four, such that
$$
             \nabla a=l b,\qquad
 b_m\in(A_0)_m\otimes C^{i+1}(L,W+1+m),\qquad b=\sum b_m.
$$
Then $l\nabla b=\nabla^2 a=0$.

We modify $b$ without changing $lb$ so that $\nabla b$ vanishes in all degrees below nine.
Let $c_m=(\nabla b)_m$.
If $m$ is the smallest index with $c_m\ne0$, then $Dc_m=-\tau\w c_{m-1}=0$ by $\nabla^2=0$ and
\[
 c_m\in\ann_{A_0}(l)_m\otimes C^{i+2}(L,W+1+m)
\]
since $l\nabla b=0$.
For $m\le8$ the excess $4-2(1+m)/5$ is positive.
By Theorem~\ref{estimate} in rank $\dim H<r$, we can solve $Dh_m=c_m$ componentwise in a basis of $\ann_{A_0}(l)_m$, so $lh_m=0$.
Replacing $b_m$ by $b_m-h_m$ preserves $lb$ and changes $\nabla b$ to $\nabla b-c_m-\tau\w h_m$.
Thus $c_m$ becomes zero and all components except $c_m,c_{m+1}$ are unchanged.
Since $(A_0)_9=\kk u^3s^3t^3$ and $(A_0)_m=0$ for $m>9$, this procedure and $\nabla^2=0$ yield
$$
       \nabla b=u^3s^3t^3\gamma,\qquad
          D\gamma=0,\qquad \gamma\in C^{i+2}(L,W+10).
$$

We pass from the parameters to polynomials on $V$ by the linear map
$$
  \mathcal M(u^e s^f t^g)
       =(3)_e(3)_f(3)_g\,x^{3-e}y^{3-f}z^{3-g}
                    \qquad(0\le e,f,g\le3).
$$
We extend $\mathcal M$ linearly over the algebra of polynomial forms on $V$.
Multiplication by $u,s,t$ before applying $\mathcal M$ differentiates the corresponding powers of $x,y,z$ in the product.
Since $\dR y=\dR x+\dR p$ and $\dR z=\dR x+\dR q$, the product rule yields $D\mathcal M=\mathcal M(D+\tau\wedge+l\,\dR x\wedge)$.
Since $\nabla a=lb$ and $(3)_3=1$, we have
$$
 D\mathcal M(\dR x\w a+b)=\mathcal M\big(\dR x\w(l b-\nabla a)+\nabla b\big)=\gamma.
$$
The form $\mathcal M(\dR x\w a+b)$ has weight $W+10=w$ and exterior degree $i+1=j-1$.

We show that $\gamma$ has a primitive central on $E$.
For $m=9$ the excess $4-2(1+m)/5$ is zero, so we adjoin a label $P\in\{p,q\}\setminus T_L$ to $L$.
Then $L+P$ is sparse with $d_H(L+P)=d_H(L)-1$, and $\gamma$ is closed in $C^{i+2}(L+P,W+10)$ with excess one.
By Theorem~\ref{estimate} in rank $\dim H<r$ there exists $\rho\in C^{i+1}(L+P,W+10)$ with $D\rho=\gamma$.
Interchanging $y,z$ interchanges $p,q$, so we may assume that $P=p$.
In a generating product for $3(L+p)$, let $k$ be the number of factors from the three new labels $p$.
Expanding $p^k=(y-x)^k$ yields a linear combination of products of labels of $3E$.
If $k=3$, the complementary labels in $3L$ span $H$ and $z$ belongs to the complement in $3E$.
If $k<3$, both $x$ and $y$ belong to the complement in $3E$, so its span contains $p=y-x$ and hence $H$ as well as $x$.
Thus $\rho$ is central on $E$ and $\mathcal M(\dR x\w a+b)-\rho$ is closed.

It remains to identify the class of this lift in the quotient.
Each summand of positive parameter degree is central on $E$ after applying $\mathcal M$, since the complementary labels in $3L$ span $H$ and at least one label from $3E\setminus H$ belongs to the complement.
Since $b_m=0$ for $m<4$, the part of parameter degree zero becomes $x^3y^3z^3\,\dR x\w\alpha$.
By Lemma~\ref{release} this form satisfies the bounds for $3E$ at every hyperplane other than $H$ and the bound for $3E+v$ at $H$.
Its component at $H$ is $\bar x^9\,\dR\bar x\w\alpha$ since $y+H=z+H=x+H$.
Thus the connecting map from the summand at $H$ is zero.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{estimate}]
If $T_E=0$, then $T_L=0$ at every critical hyperplane $H$.
By Proposition~\ref{interp} with $Z=H$ and Lemma~\ref{lift}, the connecting map from the summand at $H$ is zero, a contradiction.

Suppose that $T_E\ne0$ and let $U$ be a minimal nonzero tight subspace of $E$.
Since the critical hyperplanes have zero intersection, there exists a critical hyperplane $H$ with $U\nsubseteq H$.
The subspace $T_L$ is tight in $E$, whence $U\cap T_L$ is tight in $E$.
Since $U\cap T_L\subseteq U\cap H\ne U$, the minimality of $U$ implies that $U\cap T_L=0$.

If $\dim U=1$, then both labels in $U$ belong to $E\setminus H$.
Let $x,y$ be these labels after normalization, so that $x=y$ and $p=0$.
Then $q\notin T_L$ by sparsity.
By Lemma~\ref{one} each class in $H^i(C(L,W))$ has a representative $\alpha$ with $\dR q\w\alpha=0$.
Since $\tau=t\,\dR q$, the first assertion of Proposition~\ref{interp} holds for $\alpha$ with $\theta_m=0$ for $1\le m\le4$.
This contradicts the criticality of $H$ by Lemma~\ref{lift}.

Finally, let $\dim U=b\ge2$ and $Z=U\cap H$.
Since $\dim Z=b-1>0$, the minimality of $U$ implies that $Z$ is not tight, whence $|L\cap Z|\le2(b-1)-1$.
Thus $|(E\cap U)\setminus H|\ge 2b-(2(b-1)-1)=3$.
Since $|E\setminus H|=3$, all three labels belong to $U$ and $|L\cap Z|=2\dim Z-1$.
Hence $p,q\in Z$ and $Z\cap T_L=0$.
Proposition~\ref{interp} under condition (b) and Lemma~\ref{lift} now contradict the criticality of $H$.
This proves Theorem~\ref{estimate}.
\end{proof}

Zhou \cite[Theorem~1]{Zhou} allows four deletions from eight arbitrary bases over $\F$.
For two bases repeated three times each, two deletions are possible.

\begin{corollary}\label{top}
Let $X_1,\ldots,X_n$ be a basis of $V$ with $n\ge1$, and let $E$ satisfy $d_V(E)=0$.
For any two distinct labels $v,w$ of $3E$ there exists a sublist $I=(u_1,\ldots,u_{4n})$ of $3E\setminus\{v,w\}$ such that
\[
 \langle 3E\setminus(I\cup\{v\})\rangle=V,\qquad
 [X_1^4\cdots X_n^4]\prod_{i=1}^{4n}u_i\ne0.
\]
For all $\lambda_1,\ldots,\lambda_{4n}\in\kk^\times$, the subset sums of $(\lambda_i u_i)_{i=1}^{4n}$ cover $V$.
\end{corollary}
\begin{proof}
We first prove by induction on $n$ that $H^n(C(E,5n))\to H^n(\om(V)_{5n})$ is surjective even with $v$ removed from $3E$ for $n>0$.
In exterior degree $n$ each one-variable factor must contribute weight at least five to cohomology.
Thus the class of $X_1^4\cdots X_n^4\,\dR X_1\w\cdots\w\dR X_n$ spans the one-dimensional space $H^n(\om(V)_{5n})$, and all other monomial $n$-forms of weight $5n$ are exact.

The case $n=0$ is immediate.
For $n\ge1$ we saturate $M=3E\setminus\{v\}$ along $v$.
For $v\notin K$ let $Q=|E\setminus K|\ge2$.
After $a\ge0$ additions, $m=3Q-1+a$ in Lemma~\ref{release} and only $e=1$ contributes in degree $n$.
By \eqref{defbound} the excess on $K$ is at least
\[
 2(n-1)-2(5n-3Q-a)/5-(Q-2)=(Q+2a)/5>0.
\]
Thus each addition induces a surjection on $H^n$ by Theorem~\ref{estimate}.
By \eqref{defbound}, $d_{\bar V}(\bar E)=0$.
In a basis beginning with $v$, tensoring $v^4\dR v$ with a nonzero top class on $\bar V$ of weight $5(n-1)$ yields a generator of $H^n(\om(V)_{5n})$.
Thus induction yields surjectivity at saturation and hence before saturation.
Some generating product $\prod_{u\in I}u$ of $\cP_{4n}(M)$ satisfies $[X_1^4\cdots X_n^4]\prod_{u\in I}u\ne0$.

If $w\in I$, let $B$ be a basis in $M\setminus I$ and expand $w=\sum_{b\in B}a_b b$ as in \cite[Lemma~2.2]{AHgraded}.
By linearity, replacing $w$ by some $b$ with $a_b\ne0$ preserves nonvanishing.
The new complement in $M$ contains the basis $(B\setminus\{b\})\cup\{w\}$.

For the matrix with columns $\lambda_i u_i$, repeating each row four times yields a matrix with permanent $(4!)^n(\prod_i\lambda_i)[X_1^4\cdots X_n^4]\prod_i u_i\ne0$, since the four columns assigned to each row admit $4!$ orders.
The criterion of Alon, Linial and Meshulam in Section~\ref{sec:spaces} now yields the assertion.
\end{proof}
For $n=1$ and $E=(X_1,X_1)$, three deletions allow only four subset sums when all $\lambda_i=1$, so two is best possible.

\begin{proof}[Proof of Theorem~\ref{main}]
Let $B_0=[-A\mid I_n]$ and let $E=(v_1,\ldots,v_{2n})$ be its columns viewed as linear forms in $X_1,\ldots,X_n$.
Since each block is a basis of $V=\kk^n$, we have $|E\setminus J|\ge2\codim_V J$ for $J\le V$ and hence $d_V(E)=0$.
Let $I$ be as in Corollary~\ref{top} and let $s_i$ count the labels of $I$ from column $i$.
Then $0\le s_i\le3$, $\sum_i s_i=4n$ and $\prod_{u\in I}u=\prod_i v_i^{s_i}$.
Let $z^s=\prod_i z_i^{s_i}$.
For $c=Aa-b$ the polynomial
\[
 F(z)=\prod_{j=1}^n\big(1-((B_0z)_j-c_j)^4\big)
\]
is the indicator of $B_0z=c$ on $\kk^{2n}$.
Since $\sum_i s_i=4n$, only $(-1)^n\prod_j(B_0z)_j^4$ contributes to $[z^s]F$.
Thus
\[
 [z^s]F=(-1)^n\frac{(4!)^n}{\prod_i s_i!}
           [X_1^4\cdots X_n^4]\prod_i v_i^{s_i}\ne0.
\]
Both multinomial expansions range over arrays with row sums four and column sums $s_i$.
For each array the factorial denominators agree and the numerators are $(4!)^n$ and $\prod_i s_i!$.

The remainder of $F$ modulo $z_i^4-1$ for all $i$ still contains $z^s$, since $s_i\le3$, $\deg F\le4n$ and each reduction lowers total degree.
The remainder has degree at most three in each variable.
By successive univariate interpolation there exists $(u,v)\in(\kk^\times)^{2n}$ with $F(u,v)\ne0$.
Thus $v-Au=Aa-b$, and $x=a+u$ satisfies $x-a=u$ and $Ax-b=v$.
\end{proof}

The proof of Theorem~\ref{main} permits two further forbidden values, even in one coordinate.
Let $d_i\ge0$ be integers with $\sum_{i=1}^{2n}d_i=2$ and let $S_i\subseteq\kk$ satisfy $|S_i|\ge4-d_i$.
Excluding $d_i$ labels from column $i$ in Corollary~\ref{top} ensures $s_i\le3-d_i<|S_i|$.
For $c=0$, reduction of $F$ modulo $\prod_{a\in S_i}(z_i-a)$ preserves $z^s$, so interpolation yields $(x,Ax)\in\prod_i S_i$.
For $A=(1)$, forbidden sets of sizes two and three can cover $\kk$.

For primes $p\ge7$ the same argument permits up to $\lfloor p/3\rfloor-1$ forbidden values in each coordinate.
This range also follows from Jafari \cite[Theorem~B and Corollary~1.2]{Jafari} with two bases and degree one.
His weighted estimate \cite[Theorem~2.1]{Jafari} includes \eqref{primebound} below, with $s_i=p-k$ and $a_i=p/2$ in his notation.
We include the direct proof since the excess calculation will also be needed in Section~\ref{sec:consequences}.

\begin{corollary}\label{full}
Let $q\ge4$ be a prime power and $n\ge1$.
For every $A\in\mathrm{GL}_n(\mathbb F_q)$ and $a,b\in\mathbb F_q^n$, there exists $x\in\mathbb F_q^n$ such that $x-a$ and $Ax-b$ are both nowhere zero.
In particular, the Alon--Jaeger--Tarsi conjecture holds over every finite field of order at least four.
If $q=p$ is prime and $p\ge7$, then for any $S_i,T_i\subseteq\mathbb F_p$ with $|S_i|,|T_i|\ge\lceil 2p/3\rceil+1$ for $1\le i\le n$, there exists $x\in\mathbb F_p^n$ such that $x_i\in S_i$ and $(Ax)_i\in T_i$ for all $i$.
\end{corollary}
\begin{proof}
Theorem~\ref{main} settles the case $q=5$.
For $q=p^h$ with $p$ prime and $h\ge2$, we follow the argument of Alon and Tarsi \cite[Proposition~1]{AT}.
The substitution $X\mapsto AX$ induces an automorphism of $\mathbb F_q[X_1,\ldots,X_n]/(X_1^p,\ldots,X_n^p)$ since $A$ is invertible and the $p$th power of a linear form is a linear combination of the $X_i^p$.
Thus $\prod_i(AX)_i$, the image of $\prod_i X_i$, is nonzero in this ring.
Since it is the homogeneous part of degree $n$ of $\prod_i((AX)_i-b_i)$, we have $[X_1^{d_1}\cdots X_n^{d_n}]\prod_i((AX)_i-b_i)\ne0$ for some $0\le d_i<p$ with $\sum_i d_i=n$.
Reduction modulo $\prod_{t\in\mathbb F_q\setminus\{a_i\}}(X_i-t)$ in each $X_i$ preserves this monomial since $q-1\ge p$ and each reduction lowers total degree.
The remainder has degree less than $q-1$ in each variable, so interpolation on $\prod_i(\mathbb F_q\setminus\{a_i\})$ yields the required vector.

It remains to consider primes $q=p\ge7$.
For an integer $\lceil2p/3\rceil\le k\le p-2$ let $kE$ denote the list in which each label of $E$ is repeated $k$ times.
Lemmas~\ref{central} and~\ref{release} hold over $\mathbb F_p$ by the same proofs.
We claim that
\begin{equation}\label{primebound}
 H^j(\cC(kE,w))\ne0\quad\Longrightarrow\quad 2j-2w/p\le d_V(E).
\end{equation}
Assume to the contrary that $E$ is a counterexample of minimum rank with $\ex=2j-2w/p-d_V(E)>0$.
Then $E$ spans $V$.
For each hyperplane $K$ let $T$ be a transverse variable and $Q=|E\setminus K|$.
If $p\nmid w$, let $\alpha$ represent a nonzero class.
By the Euler contraction in the proof of Theorem~\ref{estimate} we obtain a cycle $[T^{kQ}](\iota\alpha/w)$ on $K$ of degree $j-1$ and weight $w-kQ$.
Its excess is at least $\ex+(2k-p)Q/p>0$ by \eqref{defbound}.
By minimality all these cycles are exact, so subtracting the differentials of the lifted primitives makes $\iota\alpha/w$ central, a contradiction.
Thus $p\mid w$ and $\ex\ge1$.

We show that $Q\ge3$.
The line of a coloop $x$ has cohomology with basis $1,x^{k-1}\dR x$ since $k<p$.
It contributes at most $2-2k/p<1$ to $2j-2w/p$ and one to the deficiency.
By minimality a spanning list of rank at most $\dim V$ with a coloop has negative excess whenever its cohomology is nonzero.
Thus $Q\ge2$.
For any label $v$ we adjoin $v$ successively $k$ times to $k(E\setminus\{v\})$.
After $t<k$ additions, $m=k(Q-1)+t$ for $v\notin K$ in Lemma~\ref{release}.
In quotient degree $j$ the excess for $e=1$ is at least
\[
 \ex+\frac{(2k-p)Q-2(k-1)+2t}{p}\ge\frac{2k-p+2}{p}>0
\]
and is larger for $e=0$.
Each addition thus induces a surjection on $H^j$.
Since $d_V(E\setminus\{v\})\le d_V(E)+1$, the shorter list has nonzero cohomology with nonnegative excess and hence no coloop.
This excludes $Q=2$ since removing one of the two labels would make the other a coloop.

We saturate $kE$ along any nonzero vector.
At saturation $H^j=0$ by minimality and \eqref{defbound}, since a line class in degree one has weight at least $p$.
For $m=kQ+t$ with $t\ge0$, the excess in quotient degree $j-1$ for $e=1$ is at least
\[
 \ex+\frac{(2k-p)Q-2(p-1)+2t}{p}\ge\frac{6k-4p+2}{p}>0
\]
and is larger for $e=0$.
Hence each addition induces an injection on $H^j$, a contradiction.

For $d_V(E)=0$ and $n=\dim V$, the map $H^n(\cC(kE,pn))\to H^n(\om(V)_{pn})$ is surjective by the proof of Corollary~\ref{top}.
Indeed, the excess in quotient degree $n$ is at least $((2k-p)Q+2t+2)/p>0$ and the line class is represented by $v^{p-1}\dR v$.
For $k=\lceil2p/3\rceil$ and the columns of $B_0=[-A\mid I_n]$, the multinomial calculation in the proof of Theorem~\ref{main} now yields $[z^s]\prod_{j=1}^n(1-(B_0z)_j^{p-1})\ne0$ with $s_i\le k$ and $\sum_i s_i=(p-1)n$.
Let $S_{n+i}=T_i$ for $1\le i\le n$.
Reduction modulo $\prod_{a\in S_i}(z_i-a)$ preserves $z^s$ since $s_i<|S_i|$ and each reduction lowers total degree.
Interpolation yields $(x,Ax)\in\prod_i S_i$, including the case of one forbidden value since $k+1\le p-1$.
\end{proof}

\section{Values of linear forms and the number of solutions}\label{sec:consequences}

For one forbidden value per coordinate over $\mathbb F_q$, $q\ge4$, Abdul-Hadi \cite[Theorem~1.1]{AHgraded} and Jafari \cite[Theorem~1.1]{Jafari} obtained at least $\max\{\binom{n+q-4}{n},q^{n(q-3)/(q-1)}\}$ solutions, which determine all polynomials of degree at most $q-4$.
Two nonzero forms are parallel if one is a scalar multiple of the other.

\begin{theorem}\label{values}
Let $n,t\ge1$ be integers and $p$ a prime with $(p,t)=(5,1)$ or $p\ge3(t+1)$.
For $A\in\mathrm{GL}_n(\mathbb F_p)$ and $F_i,G_i\subseteq\mathbb F_p$ with $|F_i|,|G_i|\le t$, let
\[
 S=\{x\in\mathbb F_p^n:x_i\notin F_i,\ (Ax)_i\notin G_i\text{ for }1\le i\le n\}.
\]
For every nonzero linear form $\ell$ on $\mathbb F_p^n$ we have $|\ell(S)|\ge p-2t$.
Equality holds if and only if $\ell=aX_i=b(AX)_j$ for some $i,j$ and $a,b\in\mathbb F_p^\times$ with $|F_i|=|G_j|=t$ and $aF_i\cap bG_j=\varnothing$.

If $\ell$ is parallel to none of the $X_i,(AX)_i$, then $|\ell(S)|\ge\min\{p,2p-4t-3\}$ for $p\ge7$ and $|\ell(S)|\ge4$ for $p=5$.
\end{theorem}
\begin{proof}
Let $k=p-1-t$, $\delta=2k-p$ and $u=\min\{p-1,2\delta\}$.
Then $\delta\ge t$, $u\ge2t$ and either $p=5$, $k=3$ or $\lceil2p/3\rceil\le k\le p-2$ for $p\ge7$.
For a space $V$ of linear forms over $\mathbb F_p$ we work in $\Sym V/(x^p:x\in V)$.
In any basis the ideal is generated by the $p$th powers of the basis elements.
For a list $L$ of nonzero forms in $V$ let $P_L=\prod_{f\in L}f^t$.

By induction on $d=\dim V$ we prove, in this order,
\begin{align}
 P_L\ell^u&\ne0 &&\text{if $L$ is sparse and $0\ne\ell\in V$ is parallel to no label of $L$},\label{direction}\\
 P_L&\ne0 &&\text{if $\max g_L\le1$}.\label{onemore}
\end{align}
For $p=5$ Abdul-Hadi \cite[Theorem~2.1]{AHgraded} deduced \eqref{onemore} from Theorem~\ref{estimate} and the proof of Corollary~\ref{top} in \href{https://hexagonmath.org/2612.08926v1}{the first version of this paper}.
Jafari \cite[Corollary~3.4]{Jafari} proved \eqref{onemore} throughout the range above.
We need it on quotients.
The case $d=0$ is immediate.

We first prove \eqref{direction}.
Suppose $\ell\in U<V$ and $g_L(U)\ge-1$.
Then $P_{L\cap U}\ell^u\ne0$ by induction.
The projection of $L\setminus U$ to $V/U$ has nonzero product by \eqref{onemore} in smaller dimension since $g_L(J)-g_L(U)\le1$ for $J\supseteq U$.
In a basis extending one of $U$, the part of $P_L\ell^u$ of degree $t|L\cap U|+u$ in the variables of $U$ is their product, nonzero since the variables are disjoint.

We may therefore assume that
\begin{equation}\label{through}
 |L\cap J|\le2\dim J-2\qquad(\ell\in J<V).
\end{equation}
If $|L|\le2d-1$, then $g_L(J)\le-1$ for every $J$ containing $\ell$.
Thus modulo $\ell$ the list satisfies the hypothesis of \eqref{onemore} and $P_L$ is nonzero by induction.
In a basis beginning with $\ell$ this means $P_L\ell^{p-1}\ne0$, whence \eqref{direction}.

Suppose now $|L|=2d$, so $d\ge2$.
If $d\ge3$ and $\ell\in\langle x,y\rangle$ for two labels of $L$, let $L'$ be the projection of $L\setminus\{x,y\}$ modulo $\ell$.
By \eqref{through} at the inverse images of proper subspaces and $|L'|=2(d-1)$, the list $L'$ is sparse.
Only $x,y$ lie in $\langle x,y\rangle$ by \eqref{through}, so $\bar x,\bar y$ are parallel to each other but to no label of $L'$.
By induction $P_{L'}\bar x^u\ne0$, whence $P_{L'}\bar x^{2t}\ne0$ since $u\ge2t$.
Up to a nonzero scalar this is $P_L$ modulo $\ell$, proving \eqref{direction}.

It remains to prove \eqref{direction} for $d=2$ or when no pair of labels spans $\ell$.
Let $L=(f_1,\ldots,f_{2d})$ and let the rows of $B$ form a basis of the relations among $f_1,\ldots,f_{2d},\ell$.
Since any $2d-1$ labels of $L$ span $V$ by sparsity, the columns $b_1,\ldots,b_{2d},v$ of $B$ are nonzero in $W=\mathbb F_p^r$ with $r=d+1$.
The list $E=(b_1,\ldots,b_{2d})$ spans $W$ since no nonzero relation is supported on $\ell$ alone.

For $J\le W$ of codimension $c$, let $I=\{i:b_i\notin J\}$ and $e=0$ if $v\in J$, $e=1$ otherwise.
A basis of the annihilator of $J$ yields $c$ independent relations supported on the forms indexed by $I$ and, if $e=1$, on $\ell$.
By sparsity $c\le |I|+e-\dim\langle f_i:i\in I\rangle\le |I|/2+e$.
Thus $d_W(E)\le2$, and the tests with $e=0$ yield $d_{W/\langle v\rangle}(\bar E)=0$.
For a hyperplane $K$ missing $v$ the relation expresses $\ell$ in terms of $Q=|E\setminus K|$ labels.
Hence $Q\ge2$, and $Q\ge3$ if $d\ge3$.

For any list $M$ on $H$, let $\ex=2j-2w/p-d_H(M)$.
We have $H^j(\cC(kM,w))=0$ for $\ex>0$ by Theorem~\ref{estimate} and \eqref{primebound}, and also for $-\delta/p<\ex<0$.
Indeed, in this interval $p\nmid w$.
If $\alpha$ represents a nonzero class, then for some hyperplane $J$ with transverse variable $T$ and $b=|M\setminus J|\ge1$, the cycle $[T^{kb}](\iota\alpha/w)$ is not exact, by the Euler argument in Theorem~\ref{estimate}.
Its degree $j-1$ and weight $w-kb$ yield excess at least $\ex+\delta b/p>0$ by \eqref{defbound}, a contradiction.

We saturate $kE$ along $v$ in weight $pr$.
After $a\ge p-u$ additions, only $e=1$ contributes in degree $r$ in Lemma~\ref{release}.
For $v\notin K$ let $b=d_K(E\cap K)\le Q$ by \eqref{defbound}.
On $K$ the degree is $r-1$, the weight is $pr-kQ-a-1$ and the excess $\ex'$ satisfies
\[
 p\ex'=2(kQ+a+1)-(2+b)p\ge\delta Q-2u+2+(Q-b)p.
\]
For $Q\ge4$ this is positive since $u\le2\delta$.
For $Q=3$ it is at least $2-\delta+(3-b)p$, which is positive if $b\le2$.
If $Q=b=3$, then $p\ex'$ is odd and greater than $-\delta$, so the cohomology still vanishes.
For $Q=2$ we have $d=2$ and $r=3$.
The two labels of $E\cap K$ must span $K$ for the complex to be nonzero.
The two line complexes then yield cohomology in degree two only at weight $2k$, whereas $3p-2k-a-1\le2t+1+u\le2k-1$.
Thus every addition after the first $p-u$ induces a surjection on $H^r$.

Since $d_{W/\langle v\rangle}(\bar E)=0$, at saturation we tensor the top class of weight $p(r-1)$ on $W/\langle v\rangle$ with $v^{p-1}\dR v$ as in the proofs of Corollaries~\ref{top} and~\ref{full}.
Lifting back to $kE$ with $p-u$ additional labels yields a central generating product with nonzero top monomial.
If it contains all $p-u$ additional labels, the remaining labels of $kE$ span $W$.
Expanding one factor $v$ in those labels as in \cite[Lemma~2.2]{AHgraded} preserves nonvanishing for some summand.
Hence for some $0\le s\le p-1-u$ and $0\le s_i\le k$, in a basis $Y_1,\ldots,Y_r$ of $W$,
\[
 [Y_1^{p-1}\cdots Y_r^{p-1}]\,v^s\prod_{i=1}^{2d}b_i^{s_i}\ne0.
\]

We return to $V$ as in \cite[Lemma~3.1]{Jafari}.
For $z=(z_1,\ldots,z_{2d+1})^{\mathsf T}$ the multinomial calculation in the proof of Theorem~\ref{main} yields $[z_1^{s_1}\cdots z_{2d}^{s_{2d}}z_{2d+1}^s]\prod_{j=1}^r(Bz)_j^{p-1}\ne0$.
Since $s+u,s_i+t\le p-1$, we have $z_{2d+1}^u\prod_{i=1}^{2d}z_i^t\prod_{j=1}^r(Bz)_j^{p-1}\ne0$ modulo the $z_i^p$.
Let $R$ be a right inverse of $B$ and let $y=(y_1,\ldots,y_r)^{\mathsf T}$.
The substitution $z=(f_1,\ldots,f_{2d},\ell)^{\mathsf T}+Ry$ is invertible since $Bz=y$ and the $f_i$ span $V$.
It preserves the ideal of $p$th powers of linear forms.
Each $y_j$ annihilates $\prod_i y_i^{p-1}$, so $P_L\ell^u\prod_i y_i^{p-1}\ne0$.
This proves \eqref{direction}.

For \eqref{onemore} suppose $L\ne\varnothing$ and $\max g_L\le1$.
If $\max g_L=1$, let $f$ be a label in the intersection of all maximizing subspaces, which itself has $g_L=1$.
Otherwise let $f$ be any label.
Then $L_0=L\setminus\{f\}$ is sparse.
If $L_0$ has no label parallel to $f$, then $P_{L_0}f^u\ne0$ by \eqref{direction}, so $P_L\ne0$ since $t\le u$.
Otherwise let $c\in\{1,2\}$ count these labels.
Modulo $f$ the other labels of $L_0$ have at most $2(j+1)-c\le2j+1$ projections in each $j$-dimensional subspace.
By induction their product with powers $t$ is nonzero.
Up to a nonzero scalar, multiplying this product by $f^{(c+1)t}$ yields the part of $P_L$ of lowest degree in $f$, which survives since $(c+1)t\le3t<p$.

If $\prod_i f_i^{a_i}\ne0$ modulo $p$th powers, we may forbid up to $a_i$ values for each $f_i$.
Indeed, enlarge the forbidden sets $D_i$ to size $a_i$.
The highest homogeneous part of $\prod_i\prod_{b\in D_i}(f_i-b)$ contains a monomial with all exponents below $p$.
Reduction modulo $X_j^p-X_j$ preserves this monomial since total degree decreases at each reduction.
Interpolation yields a point avoiding all the forbidden values.

Let $L$ consist of the two bases $X_i,(AX)_i$, so $L$ is sparse.
Let $c$ count the labels parallel to $\ell$.
For $c\ge1$ we restrict to $\ell(x)=z$ with $z$ allowed by these labels.
After translation the other forms on $\ker\ell$ are their projections modulo $\ell$, with translated forbidden sets.
Any $j$-dimensional subspace contains at most $2(j+1)-c\le2j+1$ projections, so $z\in\ell(S)$ by \eqref{onemore}.
Since each basis contributes at most one parallel label, exactly $2t$ values are missing if and only if $\ell=aX_i=b(AX)_j$ and $aF_i,bG_j$ are disjoint sets of size $t$.

Suppose $c=0$.
If $|\ell(S)|\le u$, then \eqref{direction} permits all values in $\ell(S)$ to be forbidden for $\ell$, a contradiction.
For $p\ge7$ this yields $|\ell(S)|\ge\min\{p,2p-4t-3\}>p-2t$ since $p>2t+3$.

For $p=5$ we may enlarge $F_i,G_i$ to singletons $\{a_i\},\{b_i\}$.
For $z\ne\ell(a)$ consider $H=\{(X,Y):\ell(X)=zY\}$, where $a=(a_i)_{i=1}^n$.
On $H$ the $X_i-a_iY$ are independent since $X=aY$ forces $(\ell(a)-z)Y=0$.
The basis $(AX)_1-b_1Y,\ldots,(AX)_n-b_nY,Y$ restricts to nonzero forms since $c=0$.
Each $j$-dimensional subspace of $H^*$ contains at most $j+1$ of them since the restriction map has a one-dimensional kernel.
Thus \eqref{onemore} for the $2n+1$ forms yields $(x,y)\in H$ where none vanishes.
Hence $x/y\in S$ and $\ell(x/y)=z$, proving $|\ell(S)|\ge4$.
\end{proof}

For $A=I_n$ and $\ell=X_1$, disjoint sets $F_1,G_1$ of size $t$ yield $|\ell(S)|=p-2t$.
The bound four is also best possible over $\F$.
Let the input and output bases be $X,Y,X+Y+Z$ and $X+2Y,X+3Y,X+4Y+Z$, with zero forbidden for every form.
None is parallel to $Z$, but on $Z=0$ they represent all six directions in two variables.
Hence $Z$ takes exactly four values.

For $p\ge4t+3$, Jafari \cite[Corollary~3.4, (3.6)]{Jafari} also yields Theorem~\ref{values} by restriction to $\ell(x)=z$.
His criterion with $s=t+1$ allows the $2\dim J+2$ projected labels possible in each $J$, since $\rho=(\lfloor p/s\rfloor+1)/2>2$ or $p=4s-1$ and the strict upper bound in (3.6) is three.
For $3(t+1)\le p<4t+3$ the nonparallel bound is $2p-4t-3$.

On the grid of allowed inputs the Alon--F\"uredi bound \cite[Theorem~5]{AF} involves only the $n$ output factors (see also \cite[Theorem~1.1 and Lemma~2.1(b)]{BCPS}).
For $q=5$ we use affine spanning to count common zeros of $n+1$ polynomials.

\begin{corollary}\label{count}
Under the hypotheses of Corollary~\ref{full}, let $N$ count the vectors $x$ for which $x-a$ and $Ax-b$ are nowhere zero.
For $n=h(q-2)+r$ with $0\le r<q-2$ we have
\[
 N\ge(q-1)^{n-h-1}(q-1-r)\ge(q-1)^{n(q-3)/(q-2)}.
\]
For $q=5$ and $n=3h+r$ with $h\ge1$, we have $N\ge\frac74\,16^h-4^h$ if $r=0$, $N\ge\frac{15}{4}\,16^h-4^h$ if $r=1$ and $N\ge11\cdot16^h-4^{h+1}$ if $r=2$.
For $q=5$ the minimum over $A,a,b$ is $3$ for $n=1$, $8$ for $n=2$ and $24$ for $n=3$.
\end{corollary}
\begin{proof}
Let $S_i=\mathbb F_q\setminus\{a_i\}$ and $P=\prod_i((AX)_i-b_i)$.
Reduction modulo $\prod_{z\in S_i}(X_i-z)$ preserves values on $\prod_i S_i$ without increasing total degree.
The remainder of $P$ is nonzero precisely at the solutions on this grid, hence not identically zero by Corollary~\ref{full}.
For $s=q-1$, $d=n$ and $l=1$ in \eqref{grid}, the first tuple has $h$ entries $q-2$ followed by $r$ and zeros.
Subtracting the bound in \eqref{grid} from $(q-1)^n$ yields $(q-1)^{n-h-1}(q-1-r)$.
Concavity of $\log(q-1-z)$ on $[0,q-2]$ yields $q-1-r\ge(q-1)^{1-r/(q-2)}$.

Suppose $q=5$ and $n\ge3$.
The remainders of $P,X_1P,\ldots,X_nP$ are linearly independent, since a nontrivial relation would yield a nonzero affine linear polynomial vanishing on all solutions, contrary to Theorem~\ref{values} with $t=1$.
Their common zeros on the grid are exactly the zeros of $P$.

We determine the $(n+1)$st tuple in \eqref{grid} for $s=4$ and $d=n+1$.
Let $n-1=3k+j$ with $0\le j\le2$ and let $m=n-k-1$.
Consider the tuples starting with $k$ threes followed by $j$.
For an earlier tuple the next entry after the $k$ threes is either $j+1$, with $m+1$ tails of sum at most one, or $j+2$, with only the zero tail and only if $j\le1$.
Thus $m+1+\mathbf{1}_{\{j\le1\}}=n+1-h$ tuples precede this block.
In the block the tails have sum at most two, so the first $m$ are $e_1+e_i$ for $i=1,\ldots,m$ in this order, where $e_i$ are the unit vectors of $\mathbb Z^m$.
Since $1\le h\le m$, the required tail is $e_1+e_h$, including $2e_1$ for $h=1$.
By \eqref{grid}, $N\ge(4-j)4^m-4^{m-1}-4^{m-h}$.
For $r=0,1,2$ the pairs $(j,m)$ are $(2,2h),(0,2h),(1,2h+1)$ in this order, proving the bounds.

The general bound yields $N\ge3$ for $n=1$ and $N\ge8$ for $n=2$, while $h=1$ and $r=0$ yield $N\ge24$.
For $A=(1)$, $a=0$, $b=1$ there are three solutions.
For $A=\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$ and $a=b=0$ the conditions are $x_2\ne0$ and $x_1/x_2\in\{2,-2\}$, so there are eight.
Their direct sum has $3\cdot8=24$ solutions.
\end{proof}

\section*{\large Acknowledgement}
\noindent
This work is supported by the National Natural Science Foundation of China, grant no.~12371335.

\section*{\large Declaration of generative AI and AI-assisted technologies}
\noindent
The authors used a large language model during the preparation of this
manuscript for assistance with mathematical exploration, checking
arguments, organization and language editing. The authors are responsible
for the mathematical statements, proofs, references and final text.

\par\bigskip
\noindent
\begin{minipage}[t]{.48\textwidth}
\small\raggedright
\textbf{Guoqing Wang}\\[.25em]
School of Mathematical Sciences\\
Tiangong University\\
Tianjin 300387, P.R. China\\
\textit{E-mail address}:
\href{mailto:gqwang1979@aliyun.com}{\texttt{gqwang1979@aliyun.com}}
\end{minipage}\hfill
\begin{minipage}[t]{.48\textwidth}
\small\raggedright
\textbf{Wenkai Yang}\\[.25em]
Center for Combinatorics\\
Nankai University\\
Tianjin 300071, P.R. China\\
\textit{E-mail address}:
\href{mailto:9820250116@nankai.edu.cn}{\texttt{9820250116@nankai.edu.cn}}
\end{minipage}
\end{document}